\documentclass[11pt,a4paper,reqno]{amsart}
\ifdefined\pdftrailerid\pdftrailerid{[<D8E5D237E535E7820FF6A693871D9E1F><D8E5D237E535E7820FF6A693871D9E1F>]}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,xurl}
\usepackage[textwidth=158mm,textheight=233mm,headheight=14pt,headsep=16pt]{geometry}
\definecolor{ink}{HTML}{144866}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdfauthor={Ke Yu},pdftitle={Sharp separation and a stability gap for spherical three-designs}]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}

\newcommand{\one}{\mathbf 1}
\newcommand{\T}{\mathsf T}
\newcommand{\op}{\mathrm{op}}
\newcommand{\E}{\mathbb E}
\newcommand{\eps}{\varepsilon}

\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\fn}[1]{\lVert#1\rVert_{\mathrm F}}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\allowdisplaybreaks[2]

\title{Sharp separation and a stability gap for spherical three-designs}
\author{Ke Yu}
\thanks{Preprint, version 1.0. ORCID \href{https://orcid.org/0009-0005-8320-6534}{0009-0005-8320-6534}.}
\date{}
\begin{document}
\begin{abstract}
Let $s(X)$ be the largest inner product between distinct points
of an equal-weight spherical three-design $X$ of size $n$.
If even one point lacks its antipode, we prove
$s(X)\ge 1/(1+\sqrt n)$, independently of the dimension.
Equality holds precisely for the regular pentagon and for the
least-eigenvalue embeddings of triangle-free strongly regular
graphs with specified parameters. Outside the equality cases,
under the same hypothesis, $s(X)\ge n^{-1/2}+c n^{-3/4}$ for
all sufficiently large $n$ and some absolute $c>0$.
Generalized quadrangles show that the order of the correction
is sharp. Its optimal coefficient remains open.
The proof combines pair midpoints with the integrality of
triple intersection counts. We also show that, when the dimension
is comparable to $n^{3/4}$ and $n$ is large, a three-design with
more than two off-diagonal inner products must extend beyond
both extreme Levenshtein nodes by distances of order at least $1/n$.
Integer row multiplicities and scalar Gegenbauer inequalities in all
degrees do not suffice for this conclusion.
\end{abstract}
\maketitle
\section{Introduction}

For a finite set $X$ of $n\ge2$ distinct unit vectors in $\R^d$ write
\[
                 s(X)=\max_{x\ne y\in X} x\cdot y .
\]
A spherical three-design averages every polynomial of degree at
most three exactly as does the orthogonally invariant probability
measure on the sphere. Thus, with equal weights and $\mu=n/d$,
its moment equations are
\begin{equation}\label{ad:mom}
 \sum_{x\in X}x=0,\qquad
 \sum_{x\in X}xx^\T=\mu I,\qquad
 \sum_{x\in X}x^{\otimes3}=0 .
\end{equation}
We allow the dimension to vary with the set. A cross polytope is a
three-design with $s(X)=0$ in every dimension at least two. Losing
even one antipode forces a positive lower bound of a different
order from the reciprocal of the number of points.

\begin{theorem}\label{ad:main}
Let $X$ be a spherical three-design of $n$ points. If $-x\notin X$
for some $x\in X$, then
\begin{equation}\label{ad:sep}
                  s(X)\ge s:=\frac{1}{1+\sqrt n}.
\end{equation}
Equality holds precisely in the following cases, up to isometry.
\begin{enumerate}
\item $X$ is the regular pentagon in dimension two.
\item For some positive integer $r$,
\[
 n=r^2(r+3)^2,\qquad d=r(r^2+3r+1),
\]
and $X$ has Gram matrix
\begin{equation}\label{ad:gram}
           G=(1-s)I+sJ-(r+3)sA ,
\end{equation}
where $J$ is the all-ones matrix and $A$ is the adjacency matrix of a
strongly regular graph with parameters $(n,d,0,r(r+1))$.
\end{enumerate}
\end{theorem}

Here the four graph parameters are the order, the degree and
the numbers of common neighbors of two adjacent and two distinct
nonadjacent vertices, respectively. The theorem applies to each
graph with the indicated parameters. It leaves the existence
problem open wherever the graphs themselves are unknown.
The examples at $r=1,2$ are the Clebsch and Higman--Sims
configurations. We use the Clebsch graph of degree five.
For the graph background see \cite{tdBVM,tdCGS,tdPlummer}.

The coefficient of $n^{-1/2}$ in \eqref{ad:sep} is best possible
even asymptotically, independently of existence questions in
the equality family. For every prime power $q$ a generalized
quadrangle of order $(q,q^2)$ from classical finite geometry gives
a three-design with
\[
 n=(q+1)(q^3+1),\qquad d=q(q^2-q+1),\qquad
 x\cdot y\in\{-1/q,1/q^2\}\quad(x\ne y)
\]
\cite[Table~1]{tdCK}. Hence $\sqrt n\,s(X)\to1$. Both these
examples and the equality configurations are universal energy
minimizers by the sharp configuration theorem of Cohn and Kumar
\cite{tdCK}. Our hypothesis imposes no energy minimality,
symmetry, or restriction on the number of distances.

\subsection{How close can the other designs come?}

By \eqref{ad:sep}, the examples above have the smallest possible
leading order for $s(X)$. For generalized quadrangles even the
order of the excess over $1/\sqrt n$ is best possible outside
the equality family. Our second theorem, stated in
Section~\ref{dg:section}, gives
\[
 \liminf_{n\to\infty} n^{3/4}\big(s(X)-n^{-1/2}\big)>0
\]
over three-designs with a missing antipode outside that family.
The generalized quadrangle examples give an upper bound $1/2$
for this limit inferior. We do not identify the limit inferior.

To obtain the gap, we prove that near the bound the inner products
cluster about two reference values determined by $d,n$. Our third
result, Theorem~\ref{dg:rigid}, gives a general criterion under
which a design with two such clusters has exactly two products.
A small uniform error on each entry and a bound on the sum of
absolute errors in each row suffice in the regime
$d\asymp n^{3/4}$ and $s(X)=O(n^{-5/12})$. A central difficulty
is to control the error in the common-neighbor count of a triple.
Even if the error is small in mean square, an integer can be
nonzero on a rare event. We show that one component of the error
has negligible second moment on the relevant exceptional events
and retains a positive fraction of the second moment at the
natural scale. Its correlation with the integer count then
forces exactness.

\subsection{Separation from the quadrature nodes}

For $n>2d$ and $d>1$, write $-a_0<0<s_0$ for the roots of
\begin{equation}\label{dg:nodeeq}
            d(n-d-1)t^2+d(d-1)t-(n-2d)=0 .
\end{equation}
In the regime below these are the two nodes of the third
Levenshtein quadrature with mass $1/n$ at $1$. Write $G$ for the
Gram matrix and $u_+=\max(u,0)$.

\begin{theorem}\label{dg:extreme}
Fix a compact subinterval of $(0,\infty)$ and set $q=n^{1/4}$.
There is a constant $c>0$ such that for all sufficiently large
$n$, every spherical three-design with $d/q^3$ in the interval
and more than two distinct off-diagonal products satisfies
\begin{equation}\label{dg:both}
 \min_{i\ne j}G_{ij}\le-a_0-c/n,\qquad
 \max_{i\ne j}G_{ij}\ge s_0+c/n .
\end{equation}
Moreover, with $I=[-a_0-c q^{-2},s_0+c q^{-3}]$,
\begin{equation}\label{dg:bothrow}
                \max_i\sum_{j\ne i}\operatorname{dist}(G_{ij},I)
                \ \ge c .
\end{equation}
\end{theorem}

Here and below the constants may depend on the chosen interval.
Theorem~\ref{dg:extreme} includes fully antipodal designs.
The joint estimate \eqref{dg:bothrow} gives larger scales, but
allows all the excess to occur on one side.
We do not know the optimal scales of the separate gaps.

The bounds in \eqref{dg:both} with $c=0$ are classical even
in each row separately. Attainment of either bound in a row
forces that whole off-diagonal row onto the two nodes
\cite[Theorem~4.3.1 and Corollary~4.3.2, pp.~70--71]{dgBoum}.
See also \cite[p.~88]{dgBoum} for \eqref{dg:nodeeq}.
In Section~\ref{dg:ends} we give quantitative estimates on the
total excess in a row. Proposition~\ref{dg:scalar} explains
why the rate in \eqref{dg:both} cannot follow from these
classical row constraints, even supplemented by integer
multiplicities, symmetry and every scalar Gegenbauer inequality.

\subsection{Relation to earlier bounds}
Delsarte, Goethals and Seidel \cite{tdDGS} developed the linear
programming theory of spherical codes and designs. For a given
graph of the equality family, Cohn, de Laat and Leijenhorst
\cite[Theorem~1.3]{adCDL} proved the optimality of the resulting
code among \emph{all} codes of the prescribed size in the
prescribed dimension. Their proof uses a trace inequality.
We identify it explicitly in Section~\ref{ad:first}.

The issue here is that the trace inequality permits a whole
range of larger dimensions. We exclude this range for designs
by passing from the individual row moments to two-point
constraints. They force every point to have a unique distant
partner, apart from two small parameter pairs settled by a
three-point identity. A midpoint argument then forces all
partners to be antipodes. No restriction on the number of
complete antipodal pairs is needed short of full antipodality.

Boyvalenkov, Danev and Nikova \cite{adBDN} study nonexistence
and distance bounds for designs of odd strength and odd size.
For exactly two products the equality case in the third Levenshtein
bound is discussed by Boyvalenkov and Stoyanova
\cite[Theorem~3.1]{adBS}. We use the same moment polynomial
for designs with arbitrary numbers of products.
Xie \cite{MPXie} studies cardinality and antipodal pairs at fixed
dimension. In particular, Theorems~21 and~28 there also suffice
for the two exceptional sizes in Section~\ref{ad:sizes}. We give
a self-contained proof throughout. The mixed inequality and the
midpoint argument share ingredients with our work on designs
near the cross polytope \cite{adMP}. We give a short finite
form that applies to arbitrary pairings. The rounding argument
in our companion work on the generalized quadrangle bound
\cite{adGQ} also uses integral triple counts. The rigidity criterion
here uses signed errors relative to the two-node quadrature.
No result of either companion is required in the proof.

\section{Row moments and the most negative pair}\label{ad:first}

Let $G$ be the Gram matrix of $X$, and assume $s(X)\le s$.
We write $g$ for a variable off-diagonal entry in a fixed row.
By \eqref{ad:mom},
\[
      \sum g=-1,\qquad \sum g^2=\mu-1,\qquad \sum g^3=-1 .
\]
In particular $\mu\ge2$ by summing $g^2(1+g)$. Equality would
give just $0,-1$ and hence an antipode in every row. Thus
$\mu>2$ and $n\ge5$, since the first moment precludes $d=1$
under the missing-antipode hypothesis. At $n=5$ we must have
$d=2$. The least of the five circular gaps is at most $2\pi/5$,
with equality only for equal gaps. Since $\cos(2\pi/5)=s$,
this settles $n=5$. Assume henceforth $n\ge6$.

Define $b=1-s$, $B=bI+sJ-G$, and let $r$ be the positive real
solution of $r(r+3)=\sqrt n$. Then $B$ is entrywise nonnegative
with zero diagonal. From $ns^2=b^2$ we obtain
\begin{align}
 \sum_j B_{ij}&=\sqrt n,&
 \sum_j B_{ij}^2&=\mu,&
 \sum_j B_{ij}^3&=b^2+3\mu s. \label{ad:rows}
\end{align}
As $GJ=0$ and $G^2=\mu G$, the matrix square satisfies
\begin{equation}\label{ad:square}
 (B^2)_{ij}=1-s^2+(\mu-2+2s)G_{ij}\qquad(i\ne j).
\end{equation}

\subsection{The trace bound}
Put $\mu_*=b(r+3)$ and $a_*=(r+2)s$. By Cauchy--Schwarz
in \eqref{ad:rows},
\begin{equation}\label{ad:slack}
 0\le\sqrt n(b^2+3\mu s)-\mu^2
       =(\mu_*-\mu)(\mu+rb)=\frac1n\tr B^3 .
\end{equation}
The last equality follows by summing
$B_{ij}(B^2)_{ij}$ using \eqref{ad:square}. Thus the nonnegativity of $\tr B^3$ in
\cite[pp.~6--8]{adCDL}, applied here to a centered tight frame,
is the row moment inequality. For the graph parameters of
Theorem~\ref{ad:main} their matrix $M$ satisfies $B=(r+3)sM$.
In particular $\mu\le\mu_*$, or $d\ge r/s$. Equality holds
precisely when all positive entries in each row of $B$ coincide.
Their common value must then be $\mu_*/\sqrt n=(r+3)s$.

There is a useful bound in the other direction. The
$B_{ij}^2$-weighted mean of $-G_{ij}$ in each row is
\begin{equation}\label{ad:t0}
       t_0=2s+\frac{b^2}{\mu}=2s+ds^2
                \ \ge\ 2s+\frac{b^2}{\mu_*}=a_*.
\end{equation}
Consequently the minimum $-t$ in any row satisfies $t\ge t_0$,
with equality only if all its off-diagonal entries are $-t$ or
$s$. Write $-a$ for the global minimum. The strict case
$\mu<\mu_*$ implies $a>a_*$, even if some points have antipodes.

\subsection{A mixed cubic}

\begin{lemma}\label{ad:mixed}
If $M\ge\max(a,2s)$, then every off-diagonal entry $-t$
of $G$ satisfies
\begin{align}
 H_M(t)&=-(M+s-Ms)t^2+(M+s+s^2(\mu-2))t-Ms(\mu-1)
 \le0. \label{ad:H}
\end{align}
\end{lemma}
\begin{proof}
For $z,w\in[-M,s]$ we have
\begin{equation}\label{ad:point}
              zw(z+w-2s)\le\frac{sM}{s+M}(z-w)^2 .
\end{equation}
Only opposite signs matter. Take $z>0$, $w=-uz$ with $u>0$,
and divide the left side by $(z-w)^2$ to get
$u(2s+(u-1)z)/(1+u)^2$.
For $u\le1$ this is at most $s/2$. For $1\le u\le M/s$ use
$z\le s$ to get the bound $su/(1+u)$. Finally, for $u\ge M/s$
use $z\le M/u$ to bound the ratio by
$((2s+M)u-M)/(1+u)^2$.
Its derivative has the sign of $2s+3M-(2s+M)u$, nonpositive
in this range since $M\ge2s$. This proves \eqref{ad:point}.

Now fix $x\cdot y=-t$ and use $z=x\cdot v$, $w=y\cdot v$ for
$v\in X\setminus\{x,y\}$. By \eqref{ad:mom}, after removing
the two terms,
\[
 \sum zw(z+w)=2t(1-t),\quad
 \sum zw=-t(\mu-2),\quad
 \sum(z-w)^2=2(1+t)(\mu-1-t).
\]
Summing \eqref{ad:point} and multiplying by $(M+s)/2$ gives
\eqref{ad:H}.
\end{proof}

Suppose now that $\mu<\mu_*$. Since $a>a_*>2s$ we may take
$M=t=a$ in \eqref{ad:H}. Dividing by $a(1-s)$, and also using
\eqref{ad:square} at the same pair, gives
\[
       a(1-a)\le s(\mu-2),\qquad
       a(\mu-2+2s)\le1-s^2.
\]
Eliminating $\mu$ yields
\[
  0\ge a^2(1-a)+2as^2-s(1-s^2)
     =-(a-b)(a-a_*)(a+(r+1)s).
\]
It follows, without dividing by $1-a$, that
\begin{equation}\label{ad:small}
             a\ge 1-s,\qquad \mu\le 3-s .
\end{equation}

\section{A finite inequality for arbitrary pairings}\label{ad:pairs}

\begin{lemma}\label{ad:mid}
Suppose $X$ is a spherical three-design with a missing antipode.
Let $\sigma\ge0$ be any upper bound for the inner products of
distinct points. In every partition into pairs $\{x_i^+,x_i^-\}$
there is a pair satisfying
\[
            x_i^+\cdot x_i^-\ge -2\sigma-d\sigma^2 .
\]
\end{lemma}

\begin{proof}
Write $x_i^\pm=u_i\pm v_i$. Set $w_i=\norm{u_i}^2$,
$\eta=\max_i w_i$, $E=\sum_i w_i$, $\gamma=n/(2d)$.
Then $E>0$, and
\[
 u_i\cdot v_i=0,\quad \norm{v_i}^2=1-w_i,\quad
 \sum_i u_i=0,\quad \sum_i(u_iu_i^\T+v_iv_i^\T)=\gamma I.
\]
For each ordered pair $i,j$ abbreviate
\[
 p=u_i\cdot u_j,\qquad h=v_i\cdot v_j,\qquad
 e=u_i\cdot v_j,\qquad f=v_i\cdot u_j .
\]
For $i\ne j$, averaging the two products with equal signs,
and then the two with opposite signs, gives $|h|\le\sigma-p$.
Thus $D_{ij}=(\sigma-p)^2-h^2$ is nonnegative off the diagonal.
Since $p\le(w_i+w_j)/2$, with equality on the diagonal, symmetry
yields
\[
              \sum_{ij}D_{ij}p\le\sum_{ij}D_{ij}w_i .
\]

For each $i$ the row sum of $D$ is
\[
 \sum_j D_{ij}=\gamma(d\sigma^2-1)+\gamma w_i+\sum_j(p^2+f^2),
\]
by the second moment applied to $v_i$. Since
$\sum_{ij}(p^2+f^2)=\sum_{ij}(p^2+e^2)=\gamma E$, this gives
\begin{equation}\label{ad:up}
              \sum_{ij}D_{ij}p\le\gamma(d\sigma^2-1+2\eta)E .
\end{equation}

For a lower bound, contract the cubic tensor in \eqref{ad:mom}
with $u_i^{\otimes3}$ and $u_i\otimes v_i\otimes v_i$,
respectively. Summing over $i$ gives
\[
 \sum_{ij}p^3=-3\sum_{ij}pe^2,\qquad
 \sum_{ij}ph^2=-\sum_{ij}pf^2-2\sum_{ij}hef .
\]
Use symmetry to interchange $e,f$ under summation. Both vanish
on the diagonal, so $2hef\ge-(\sigma-p)(e^2+f^2)$ everywhere.
Consequently
\begin{align*}
 \sum_{ij}D_{ij}p
   &= -2\sigma\sum_{ij}p^2-2\sum_{ij}pe^2+2\sum_{ij}hef\\
   &\ge -2\sigma\sum_{ij}(p^2+e^2)=-2\sigma\gamma E.
\end{align*}
Together with \eqref{ad:up} this implies
$2\eta-1\ge-2\sigma-d\sigma^2$. The left side is the largest
inner product within a pair.
\end{proof}

Return to our special value $\sigma=s$ and put
$T=\sqrt{(1+s)/2}$. A given $x\in X$ has at most one partner
$y$ with $x\cdot y<-T$. Two distinct such partners would satisfy
\[
              2T<\abs{x\cdot(y+z)}\le\norm{y+z}\le2T .
\]
If every row has such a partner, symmetry gives a partition into
pairs, each realizing the minimum of both its rows.
By \eqref{ad:t0} every pair then has product at most $-t_0$.
Lemma~\ref{ad:mid} forces equality for some pair. In either
of its rows all other off-diagonal entries are $s$, since
$-t_0<-T$ occurs only once. But $-t_0+(n-2)s>-1$, a contradiction.
We conclude that
\begin{equation}\label{ad:missing}
     \text{some row has minimum }-t\text{ with }t\le T.
\end{equation}

\section{Excluding positive trace}\label{ad:sizes}

Assume $\mu<\mu_*$. Take the row from \eqref{ad:missing}. By
the cubic and quadratic moments,
$1=-\sum g^3\le t\sum g^2=t(\mu-1)$.
Therefore \eqref{ad:small} implies
\[
                        \tfrac12<t\le T.
\]
We first exclude this interval for all but two parameter pairs.

\subsection{A forbidden interval}
Lemma~\ref{ad:mixed} with $M=1$ gives
\begin{equation}\label{ad:F}
 F(t)=-t^2+(1+s+s^2(\mu-2))t-s(\mu-1)\le0 .
\end{equation}
At fixed $0\le t\le1$ the expression decreases in $\mu$ for $s>0$,
and is nonincreasing in $s$ for $\mu\ge2$, $0\le s\le1/2$,
since the latter derivative is at most $(2s-1)(\mu-2)$.
For $n\ge19$ first substitute the upper bound $\mu=3-s$,
giving
\[
               -t^2+(1+s+s^2-s^3)t+s^2-2s .
\]
This also decreases in $s$ on $[0,0.19]$, since its derivative
is at most $-1+4s-3s^2$.

For $6\le n\le18$, integrality of $d$ and $2< n/d\le3-s$
exclude $n=6$ and give the bounds in the last three lines below,
except for $(n,d)=(8,3),(11,4)$. In checking these lines one
can test $z=3-n/d\ge0$ and $nz^2\ge(1-z)^2$.
The ordinary line for $n=11$ uses $d=5$, and $n=14$ requires $d\ge6$.

Write $F_{S,m}$ for \eqref{ad:F} with $(s,\mu)$ replaced by
$(S,m)$. In the first line $m=3-S$ is used \emph{after}
the substitution just made. In all lines $s\le S$ and
$2U^2>1+S$. The last two columns give strict lower bounds,
with all decimals interpreted as rationals.
\[
\begin{array}{c|ccc|cc}
 n&S&m&U&F_{S,m}(1/2)&F_{S,m}(U)\\ \hline
 \ge19 &0.190&2.81&0.772&0.015&0.001\\
 7,9,11 &0.275&7/3&0.800&0.033&0.033\\
 10,12 &0.241&5/2&0.789&0.023&0.018\\
 13\text{--}18 &0.218&8/3&0.781&0.011&0.002
\end{array}
\]
Concavity now contradicts \eqref{ad:F} on $[1/2,T]$.

\subsection{The two remaining pairs}
For $(n,d)=(8,3)$ or $(11,4)$ put
\[
    M=\frac{1-s^2}{\mu-2+2s},\qquad c=0.60,\qquad u=0.77 .
\]
Equation~\eqref{ad:square} gives $a\le M$, and $M>2s$.
To use \eqref{ad:H} write
\[
 L(t)=\frac{H_M(t)}{M+s}
 =t(1-t)+st(\mu-2)-\frac{sM}{s+M}(1+t)(\mu-1-t).
\]

We have $L(c),L(u)>0$ by the table below. Concavity excludes
$-G_{ij}\in[c,u]$ for any pair of distinct points.
If a row had at most one entry below $-u$, the weighted mean
in \eqref{ad:t0} would give
\[
        \Delta:=t_0-c-\frac{(M-c)(s+M)^2}{\mu}\le0 .
\]
In fact $\Delta>0$. Choose distinct $i,j,k$ with
$x=B_{ij}$ and $y=B_{ik}$ both at least $s+u$, and set
$z=B_{jk}\ge0$. Expanding by \eqref{ad:mom}, including the
corrections for the zero diagonal, yields
\begin{align*}
 \sum_\ell B_{i\ell}B_{j\ell}B_{k\ell}
   &= ns^3+3\mu s^2-\mu s(x+y+z)+b(xy+xz+yz)\\
   &=:P(x,y,z).
\end{align*}
Each partial derivative is at least $D=b(s+u)-\mu s>0$.
On the other hand the triple sum is at most
$(s+M)(B^2)_{ij}$. Consequently
\[
        Z:=P(s+u,s+u,0)-(s+M)(1-s^2-u(\mu-2+2s))\le0 ,
\]
contrary to the last column of the table.

Here are strict lower bounds in millionths, with the enclosing
intervals for $s$ given in ordinary units.
\[
\begin{array}{c|c|rrrrr}
 n& s&L(c)&L(u)&\Delta&D&Z\\ \hline
 8 &(0.2612038,0.2612039)&10140&267&51925&65305&20543\\
 11&(0.2316624,0.2316625)&15603&1066&11029&132542&61936
\end{array}
\]
The intervals follow by squaring. To verify the bounds, enclose
$M$ by monotonicity in $s$ and use the upper endpoints for both
arguments in $sM/(s+M)$. In the remaining terms use the lower
endpoint of each positive factor for positive terms and the upper
endpoint for subtracted terms, with $t_0=2s+ds^2$ and the last
parenthesis of $Z$ evaluated as a single factor.
This finishes the exclusion of positive trace.

\section{Equality}

We have proved that $\mu=\mu_*$. Thus $d=r/s$ and all
off-diagonal entries are $-a_*$ or $s$, by \eqref{ad:slack}.
Set $A=B/((r+3)s)$. It is a zero-diagonal adjacency matrix of
degree $\sqrt n/((r+3)s)=d$. Dividing \eqref{ad:square} by
$((r+3)s)^2$ gives zero on edges and $r(r+1)$ on nonedges,
which exist because $n>2d$. In particular $s(X)=s$.

By \eqref{ad:gram} the restricted eigenvalues of $A$ are $r$
and $-r(r+2)$ of multiplicities $n-d-1$ and $d$, respectively.
Since $r(r+1)$ counts common neighbors, an irrational $r$ would
have conjugate $-1-r$. This must also be an eigenvalue of the
integral matrix $A$, so $1+r=r(r+2)$, which gives $n=5$.
For $n\ge6$ the rational algebraic integer $r$ is therefore
a positive integer.

Conversely, for a graph with the stated parameters the
common-neighbor counts give
\[
     A^2=r^2(r+2)I-r(r+1)A+r(r+1)J .
\]
On the orthogonal complement of the constants the two roots are
$r$ and $-r(r+2)$. Substitution into \eqref{ad:gram} shows that
$G$ vanishes on the constants and has eigenvalues $0,\mu_*$
on their orthogonal complement. Its unit diagonal gives rank
$n/\mu_*=d$.

A realization of $G$ therefore gives distinct unit vectors
in $\R^d$ satisfying the first two equations of \eqref{ad:mom}.
For the last one, substitution gives
\[
 \left\|\sum_{x\in X}x^{\otimes3}\right\|^2
 =\sum_{i,j}G_{ij}^3=n\big(1-da_*^3+(n-1-d)s^3\big)=0 .
\]
There are no antipodal pairs since $a_*<1$. The pentagon is
itself a three-design by the vanishing sums of the first three
powers of the fifth roots of unity. This proves Theorem~\ref{ad:main}.\hfill$\square$

\section{A gap above equality}\label{dg:section}

\begin{theorem}\label{dg:main}
There exist absolute constants $c>0$ and $n_0$ such that every
spherical three-design $X$ of $n\ge n_0$ points with a missing
antipode either attains equality in Theorem~\ref{ad:main} or satisfies
\begin{equation}\label{dg:bound}
                    s(X)\ge n^{-1/2}+c n^{-3/4}.
\end{equation}
\end{theorem}

The exponent is sharp. For the generalized quadrangle examples
in the introduction, $n=q^4+q^3+q+1$ and
$q^{-2}=n^{-1/2}+(1/2+o(1))n^{-3/4}$.
We do not determine the best constant in \eqref{dg:bound}.

It suffices to consider any sequence with a missing antipode,
$n\to\infty$ and
\begin{equation}\label{dg:limit}
                  s(X)\le n^{-1/2}+o(n^{-3/4}),
\end{equation}
and to prove eventual equality in Theorem~\ref{ad:main}.
Indeed a failure of the asserted gap would give such a sequence
outside the equality family by letting $c$ tend to zero.

We first determine the dimension and the smallest product to
second order. We choose two reference values by matching the
first three row moments. A test at a marked pair will locate
each inner product near one of those values, giving a graph. This choice
makes the error of rounding nearly orthogonal to the Gram
space. The number of common neighbors of three vertices is an
integer. We will isolate a contribution to this count whose
second moment is comparable to the mean square error of rounding
after rescaling. Its second moment outside every fixed interval about zero
is negligible. Testing the integer count against this contribution
will force the error to vanish.

\subsection{The scale of the negative products}

Choose an upper bound $\widehat s=q^{-2}$ as in \eqref{dg:limit}.
For $t=n^{1/4}$ we have $t^3\widehat s-t=o(1)$. Thus
$t^2\widehat s\to1$, and rationalizing $q-t$ gives $q=t+o(1)$.
Put
\[
 u=1/q,\qquad e=(n-q^4)/q^3,\qquad
 \widehat B=(1-\widehat s)I+\widehat s J-G,\qquad
 -a=\min_{i\ne j} G_{ij}.
\]
Here $e=o(1)$, or equivalently $nu^4=1+eu$ with $e\to0$.
The matrix $\widehat B$ is entrywise nonnegative and has zero
diagonal. We use $\circ$ for entrywise multiplication. Other
matrix products are ordinary products, and estimates over rows
and pairs are uniform unless an average is specified.

\begin{lemma}\label{dg:scale}
We have $\mu=q+3/2+o(1)$ and $a=u+(1/2+o(1))u^2$.
More precisely, if $q\ge128$ and $|e|\le1$, then
\[
 \abs{\mu-q-3/2}\le |e|+24u,\qquad
 \abs{(a-u)/u^2-1/2}\le |e|+38u .
\]
\end{lemma}
\begin{proof}
Suppose $q\ge128$ and $|e|\le1$. Write $v=\mu-q$ and
$z=(a-u)/u^2$. Sum $(g+u)^2(g-\widehat s)\le0$ over the
off-diagonal entries in one row. By \eqref{ad:mom},
\[
 (2u-u^2)\mu\le nu^4+(1+u)^2(1-u^2),
 \qquad (2-u)v\le3+e-2u^2-u^3.
\]
In particular $v\le3/2+|e|+2u$ and $u\mu\le2$.
Write $P_i=I-x_ix_i^\T$. The second and third moments also give
\begin{equation}\label{dg:frame}
 \sum_k\widehat B_{ik}(P_i x_k)(P_i x_k)^\T=\widehat s\mu P_i .
\end{equation}
Indeed the diagonal correction vanishes under projection.
Keeping a single term gives
$(t+\widehat s)(1-t^2)\le\widehat s\mu$ at each product $-t$.
The minimum $-a_i$ in each row satisfies $a_i(\mu-1)\ge1$
by the square and cube sums.

We first exclude $a\ge1/2$. In this case $1-a\le2u^2\mu$.
At a minimizing pair $i,j$, for $k\ne i,j$ we have
$\abs{G_{ik}}\le\widehat s+\abs{G_{ik}+G_{jk}}$.
Using $G^2=\mu G$ therefore gives
\[
        \mu\le2+2nu^4+4\mu(1-a)\le38 .
\]
Now $a_i\ge1/37$, so $a_i>7/8$ by the single term estimate,
since $1/(37\cdot8)>38/128^2$. Two such partners of one
point would give a negative squared norm for the sum of the
three vectors. Thus the partners give a pairing.
Lemma~\ref{ad:mid} yields $2u^2+du^4>7/8$, impossible since
$du^4=(1+eu)/\mu\le5/8$.

As $a<1/2$, the single term estimate gives $a\le3u$.
Using it once more and bounding $a^2(a+u^2)$ by $36u^3$ gives
\[
                    z\le v-1+36u.
\]
If $v<0$ then $z<0$, contradicting $a(\mu-1)\ge1$.
Finally sum $(g+a)(g-\widehat s)^2\ge0$ off the diagonal to get
\[
 (1+a)(1-u^2)^2\le (a-2u^2)\mu+a(1+eu).
\]
Since $a(1+eu-(1-u^2)^2)\le9u^2$, substitution gives
$(2-z)u\mu\le v+11u$. As $u\mu\ge1$ and $v\ge0$,
we have $z\ge2-v-11u$. Combining the bounds for $z$ yields
$v\ge3/2-24u$. The upper bound on $v$ now gives both estimates.
\end{proof}
\section{Matching the row moments}\label{dg:quadrature}

We now choose two reference products $-a_0,s_0$ by requiring
that
\[
 \sum_g(g+a_0)(g-s_0)=\sum_g g(g+a_0)(g-s_0)=0
\]
in every off-diagonal row, counting entries with multiplicity.
Thus the corresponding two-node quadrature matches the row
moments through degree three. The reference value $s_0$ need
not be an upper bound on the products.

For $d>1$ and $n>2d$, the moments in Section~\ref{ad:first}
show that the positive numbers
$a_0,s_0$ are determined by
\[
 a_0-s_0=\frac{n-\mu}{(n-1)(\mu-1)-1},\qquad
 a_0s_0=\frac{(\mu-1)^2-1}{(n-1)(\mu-1)-1}.
\]
Equivalently these ratios are $(d-1)/(n-d-1)$ and
$(n-2d)/(d(n-d-1))$. Thus the quadratic is the one obtained
for two-distance designs in \cite[pp.~56--57]{adBS}, with
ambient dimension $d$ and excess $n-2d$. We make no assumption
of rationality of its roots.
Set $b_0=a_0+s_0$. For a simple undirected graph with adjacency matrix $T$ use
\begin{equation}\label{dg:matrices}
 \begin{aligned}
 W&=\big((1-s_0)I+s_0J-G\big)/b_0,& V&=W-T,\\
 Y&=W-(s_0/b_0)J=\alpha I-G/b_0,& \alpha&=(1-s_0)/b_0 .
 \end{aligned}
\end{equation}
Here $V$ is the signed error of rounding, and $Y$ removes the
constant term from the formula for $W$. Put
\[
 L_i=\sum_j|V_{ij}|,\qquad E_i=\sum_j V_{ij}^2,\qquad
 E=\frac1n\sum_i E_i .
\]

To measure products above $s_0$ set
\[
 F=(-W)_+,\qquad \tau=\max_{i,j}F_{ij},\qquad
 m=\max_i\sum_j F_{ij},\qquad r=\max_i\sum_j F_{ij}^2 ,
\]
where the positive part is entrywise.

\begin{theorem}\label{dg:rigid}
Let $n\sim q^4\to\infty$ and consider spherical three-designs
with $\mu\asymp q$.
Form $W$ as in \eqref{dg:matrices}. Suppose a sequence of
graphs on these points satisfies
\begin{equation}\label{dg:small}
 \max_{ij}|V_{ij}|=o(1),\qquad
               \max_i L_i=o(q^2),\qquad V=W-T .
\end{equation}
Suppose also that
\begin{equation}\label{dg:minus}
            rm=O(q^3)\qquad\text{or}\qquad
            \tau^2rm^2=O(q^4).
\end{equation}
Then $W=T$ eventually. In particular the designs eventually
have exactly two off-diagonal products.
\end{theorem}

Under \eqref{dg:small} we have $m=o(q^2)$ since $F\le|V|$.
Thus $r=O(q)$ suffices for the first bound in \eqref{dg:minus}.
A simple sufficient condition for the second is
$s(X)=O(q^{-5/3})$. Indeed $b_0\asymp q^{-1}$ by the
quadrature formulas, so $\tau=O(q^{-2/3})$ and
$\tau^2rm^2\le\tau^3m^3=o(q^4)$.

For $q=n^{1/4}$, $\mu/q$ in a fixed compact subinterval of
$(0,\infty)$ and $s(X)\le Cq^{-5/3}$, the bounds in
\eqref{dg:small} may be replaced by $\delta$ and $\delta q^2$
for some $\delta>0$ depending only on the interval and $C$,
for all sufficiently large $n$. Otherwise choosing
$\delta\downarrow0$ would contradict the theorem.

\subsection{Reduction of the gap to local rigidity}

For the sequence of \eqref{dg:limit}, Lemma~\ref{dg:scale} and
the quadrature formulas give
$a_0-s_0=u-u^2/2+o(u^2)$ and $a_0s_0=u^3+u^4/2+o(u^4)$.
Hence
\begin{equation}\label{dg:nodes}
 a_0=u+u^2/2+o(u^2),\quad s_0=u^2+o(u^3),\quad
 b_0=u+3u^2/2+o(u^2).
\end{equation}
Thus the product interval differs from the reference interval
by $o(q^{-2})$ on the left and $o(q^{-3})$ on the right.
The marked test in Section~\ref{dg:joint} will convert these
two bounds into the hypotheses of Theorem~\ref{dg:rigid}.

\subsection{The general regime}

To prove Theorem~\ref{dg:rigid} suppose that $W\ne T$ along
a sequence and pass to a subsequence with $\mu/q\to\rho>0$.
The mean $E>0$ may be arbitrarily small.
By the quadrature formulas,
\[
 a_0\sim b_0\sim1/(\rho q),\qquad s_0\sim\rho^2/q^2,\qquad
                         \alpha\sim\rho q .
\]
Put $u=1/q$. By \eqref{dg:small} and \eqref{dg:matrices},
$G_{ij}=O(u)$ off the diagonal. Since $G^2=\mu G$ and
$GJ=0$, the off-diagonal entries of $W^2$ are $O(q^2)$.
The same bound holds for the codegrees in $T$, since
\[
 T^2=W^2-WV-VW+V^2
\]
and each correction is entrywise $o(q^2)$ by \eqref{dg:small}
and the bounded entries of $W$.
Call the edges of $T$ strong and the other distinct pairs weak.
Since the row sums of $W$ are $(1-s_0+ns_0)/b_0$, we have
\begin{equation}\label{dg:rows}
 |T_i|\sim\rho^3 q^3,\qquad E_i\le L_i\max_{j}|V_{ij}|=o(q^2).
\end{equation}

\subsection{The projection onto the Gram space}

Write $\Pi=G/\mu$ and $\Pi_0=J/n$ for the orthogonal projections
onto the Gram image and the constants, respectively.
Let $V_s=T\circ V$ and $V_w=V-V_s$.

\begin{lemma}\label{dg:proj}
We have
\begin{equation}\label{dg:signed}
 \sum_j(V_s)_{ij}=O(E_i),\qquad
 \sum_j V_{ij}=O(E_i),\qquad
 (V_s-V_w+V\circ V)G=0 .
\end{equation}
Moreover,
\begin{equation}\label{dg:projection}
 \fn{V\Pi}=o(\sqrt{nE}),\qquad q\fn{V\Pi_0}^2=o(nE).
\end{equation}
\end{lemma}
\begin{proof}
The first three power sums of the entries of each row of $W$
are identical by our choice of $a_0,s_0$. Subtract the second
power sum from the third. On strong pairs the summand is
$V_{ij}+O(V_{ij}^2)$ and on weak pairs it is $O(V_{ij}^2)$.
Next subtract the first power sum from the second. This gives
the two row bounds. For the matrix assertion,
$W\circ W-W=V_s-V_w+V\circ V$ acts by a scalar on the Gram
image since $(G\circ G)G=0$. Its product with $G$ has zero
diagonal by the second quadrature equation. As $G$ has unit
diagonal, the scalar is zero.

The constant projection in \eqref{dg:projection} is controlled by
$n^{-1}\sum_i O(E_i^2)$ for the squared Frobenius norm, since
$\max E_i=o(q^2)$. For the Gram projection fix $i$ and take
$f$ to be its row of $V_s$. We estimate the squared norm of
$\sum_z f_zx_z$. On its support $G_{iz}=-a_0-b_0V_{iz}$.
By \eqref{dg:signed} the squared component along $x_i$ is
$O(u^2 E_i^2)=o(q E_i)$. For the tangent component use the
signed version of \eqref{dg:frame},
\[
 \sum_z W_{iz}(P_i x_z)(P_i x_z)^\T=(\mu s_0/b_0)P_i .
\]
The right side has bounded norm. Replacing $W_{iz}$ by $T_{iz}$
costs at most $\mu\max_z|V_{iz}|=o(q)$ in operator norm by
the second moment. Thus the frame operator on $T_i$ has norm
$o(q)$, giving $\norm{\sum_z f_zP_i x_z}^2=o(qE_i)$.
Division by $\mu$ now gives $\norm{f\Pi}^2=o(E_i)$. Since
$\fn{V\circ V}=o(\fn V)$ by \eqref{dg:small}, the last equation
of \eqref{dg:signed} gives the same Frobenius estimate on the
weak part. This proves \eqref{dg:projection}.
\end{proof}

We record the resulting matrix bounds. We use $\norm{\cdot}_{\op}$
for the operator norm and $\fn{\cdot}$ for the Frobenius norm.
By \eqref{dg:small}, \eqref{dg:matrices} and \eqref{dg:projection},
\begin{equation}\label{dg:norms}
 \norm V_{\op}=o(q^2),\qquad
 \fn{VY}+\fn{VW}=o(q^2\sqrt{nE}).
\end{equation}
For the last term the contribution of $(s_0/b_0)VJ$ is
$O(u)(n\sum_i E_i^2)^{1/2}=o(q^2\sqrt{nE})$ by \eqref{dg:signed}.

The matrix $G\circ G$ acts by $\mu$ on constants and by zero
on the Gram image. On the orthogonal complement of both spaces
it differs from the identity by $o(1)$ in operator norm. Indeed
\[
 G\circ G=(1-s_0^2)I+s_0^2J
       +(b_0^2-2s_0b_0)W+b_0^2(W\circ W-W).
\]
On this space $W=\alpha I$, and $W\circ W-W$ has absolute
row sums $O(L_i)=o(q^2)$. Also $Y\circ Y$ has operator norm
$O(q^2)$ off constants by expanding $Y=\alpha I-G/b_0$.
We will use
\begin{equation}\label{dg:ysquare}
 Y^2=\alpha^2I+\beta G,\qquad
 \beta=(\mu-2+2s_0)/b_0^2\sim\rho^3q^3 .
\end{equation}
Thus $Y$ has bounded entries and squared row norms $O(q^3)$.
Both $Y^2$ and $W^2$ have entries $O(q^2)$ off the diagonal.

\section{The error in a common-neighbor count}\label{dg:tails}

Take independent uniform indices $i,j,k$ with replacement.
Define the random variables
\[
 Q_i=Q_{i;jk}=\sum_z V_{iz}Y_{jz}Y_{kz}
\]
and $Q_j,Q_k$ by cyclic permutation. These will be the principal
terms in the change of the common-neighbor count when replacing
$W$ by $T$. Write $\norm{\cdot}_2$ for the root mean square
on random indices, and put $\sigma^2=E/q^2=o(1)$.

\begin{lemma}\label{dg:second}
We have
\[
 \E Q_i^2=(\rho^6+o(1))\sigma^2,\qquad \E Q_i Q_j=o(\sigma^2).
\]
The same estimates hold after inserting the indicator of distinct
indices, retaining the normalization $n^{-3}$.
\end{lemma}
\begin{proof}
Summing over $j,k$ first gives
\begin{align*}
 n^3\E Q_i^2&=\tr\big(V^\T V(Y^2\circ Y^2)\big),\\
 Y^2\circ Y^2&=(\alpha^4+2\alpha^2\beta)I+\beta^2(G\circ G).
\end{align*}
By \eqref{dg:projection} and the action of $G\circ G$ on the
three spaces above, $\tr(V^\T V(G\circ G))=(1+o(1))nE$.
This gives $n^3\E Q_i^2=(\rho^6+o(1))q^6 nE$.
For the cross term the unnormalized sum is
\[
          \sum_{z,w}(VY)_{zw}(VY)_{wz}(Y^2)_{zw}.
\]
The off-diagonal terms cost $O(q^2)\fn{VY}^2=o(q^6 nE)$ by
\eqref{dg:norms}. The diagonal costs $O(q^3)\sum_i E_i^2$
since $(VY)_{ii}=O(E_i)$ by \eqref{dg:signed} and $W=T+V$.

When $i=j$ or $i=k$ the sum of $Q_i^2$ costs $O(q^4)nE$ by
bounded entries of $Y$ and $\norm Y_{\op}=O(q^2)$.
For $j=k$ it is $\fn{V(Y\circ Y)}^2=o(q^6 nE)$ by
\eqref{dg:projection} and the bounds $O(q^3)$ and $O(q^2)$ for
$Y\circ Y$ on and off constants. This proves the last assertion
by Cauchy--Schwarz.
\end{proof}

\subsection{Centering a nonnegative weight}

We allow arbitrary nonnegative weights. For the next lemma
alone we need only the design identities, $n\sim q^4$,
$\mu\asymp q$, the off-diagonal bound $|G_{ij}|=O(q^{-1})$,
$m=O(q^2)$ and \eqref{dg:minus}.
We also require bounded operator norm
of $G\circ G$ on $\one^\perp$.

\begin{lemma}\label{dg:weighted}
Let $h\ge0$ satisfy
\begin{equation}\label{dg:tailhyp}
             \max_z h_z=o(1),\qquad L=\sum_z h_z=o(q^2).
\end{equation}
Write $e=\sum_z h_z^2$ and
\[
 h'=h-\frac{L}{n}\one,\qquad D_{jk}=\sum_z h'_zY_{jz}Y_{kz}.
\]
Then
\begin{equation}\label{dg:weightedconclusion}
 \sum_{j,k}D_{jk}^2=O(q^6 e),\qquad
 \sum_{j,k}|D_{jk}|^3=o(q^6 e).
\end{equation}
For $j\ne k$, replacing $h'$ by $h$ changes $D_{jk}$ by $o(1)$
uniformly. All estimates are uniform whenever \eqref{dg:tailhyp}
is uniform.
\end{lemma}

\begin{proof}
The square sum is the quadratic form of $Y^2\circ Y^2$
at $h'$. Since $h'\perp\one$ and $\norm{h'}^2\le e$, the
formula in Lemma~\ref{dg:second} gives $O(q^6e)$.
Write $\lambda=s_0/b_0$ and $H=\diag(h)$. Our aim is to control
the negative entries of $D$ before using the design identities.
The use of the centered square sum matters here. An entrywise
$o(1)$ bound on the change from centering off the diagonal
does not by itself control the sum of its absolute cubes.

If a matrix has the form $GA$ for some real matrix $A$, the
cubes of each column sum to zero by the third moment. In particular,
to show that the sum of absolute cubes of a matrix $B$ is
$o(q^6e)$ it suffices to show this for its negative part and
for its difference from such a matrix. Indeed the negative part
is Lipschitz and the positive and negative cubes of $GA$
have equal total magnitude. For $D$ the difference obtained by
replacing the left factor $Y$ by $-G/b_0$ is
$\alpha\diag(h')Y$. The sum of its absolute cubes is
$O(q^6)\sum_z|h'_z|^3=o(q^6e)$ since $Y$ has bounded entries
and squared row norms $O(q^3)$.

\smallskip\noindent\emph{Terms with a negative factor.}
Let $w=Fh$, $p=\tau+q^{-1}$ and $M=FHF$. Note that
\begin{equation}\label{dg:prm}
                  prm=O(q^3).
\end{equation}
In fact $\tau=O(1)$ and $r\le \tau m=O(q^2)$, so in the
second alternative of \eqref{dg:minus} we may use
$\tau\sqrt{r}\,m=O(q^2)$. The entries of $F^2$ are at most
$r$ and its row sums are at most $m^2$. Thus
\[
 \fn M^2=h^\T(F^2\circ F^2)h\le rm^2e,\qquad
          \max_{j,k} M_{jk}\le\min(r\max h,\tau^2L).
\]
The sum of the cubes of $M$ is $o(q^6e)$ by \eqref{dg:minus}.

For $C=YHF$ we have $C_{jk}\ge -M_{jk}-\lambda w_k$ as
$Y\ge-F-\lambda J$ entrywise. By \eqref{dg:ysquare},
\[
 \fn C^2=\sum_{z,t}h_z h_t (Y^2)_{zt}(F^2)_{zt}
          \ll(q^3r+q m^2+q^2rm)e.
\]
Indeed off the diagonal $(Y^2)_{zt}$ has upper bound
$O(q)+O(q^2)F_{zt}$, and $\norm F_{\op}\le m$.
Hence $\lambda(\max w)\fn C^2=o(q^6e)$, using
$\max w\le \tau L$ and \eqref{dg:prm}.
The negative cubes of $C$ have total magnitude $o(q^6e)$.
Use the cubes of $2M$ when $M_{jk}\ge\lambda w_k$ and
otherwise $2\lambda w_k C_{jk}^2$. Replacing $Y$ in $C$ by
$-G/b_0$ costs $\alpha HF$, with sum of absolute cubes at most
$O(q^3)\tau r\sum h_i^3=o(q^6e)$. The linearity argument
therefore proves
\begin{equation}\label{dg:mixed}
                  \sum_{jk}(|C_{jk}|^3+M_{jk}^3)=o(q^6e).
\end{equation}

\smallskip\noindent\emph{Terms from the constant matrix.}
Set $g=|Yh|+w$, with absolute values taken entrywise. Then
\begin{equation}\label{dg:shift}
         \norm g=O(q^2\sqrt e),\qquad p\sum_j g_j^3=o(q^5e).
\end{equation}
For the norm use the operator norms of $Y,F$.
For the cube bound, $w_j^2\le re$ and $\sum w_j\le mL$
give $p\sum w_j^3\le prmLe=o(q^5e)$. Put
$y=-Gh/b_0=Yh-\alpha h$. Its cubes sum to zero, it has
norm $O(q^2\sqrt e)$ and
\[
                 y\ge -w-(\lambda L+\alpha\max h)\one .
\]
As the coefficient of $\one$ is $o(q)$, the same splitting
of the negative cubes bounds the sum of absolute cubes of $y$
by $O(\sum w_j^3)+o(q^5e)$. The term $\alpha h$ has absolute
cubic sum $o(q^3e)$, proving \eqref{dg:shift}.

Now put $P=Y+F+\lambda J$, which is nonnegative. Since
\[
 D=(P-\lambda J)H(P-\lambda J)-C-C^\T-M-(L/n)Y^2 ,
\]
we have, for $j\ne k$,
\begin{equation}\label{dg:negative}
 (-D_{jk})_+
 \le |C_{jk}|+|C_{kj}|+M_{jk}+O(q^{-1})(g_j+g_k)+o(1).
\end{equation}
Here $\lambda Ph\le\lambda g+\lambda^2L\one$ and the
off-diagonal centering cost is $O(q^2L/n)=o(1)$, which proves
the assertion on replacing $h'$ by $h$.
The diagonal of $D$ has square sum $\norm{(Y\circ Y)h'}^2
=O(q^4 e)$, since $h'$ is centered. Thus its absolute cubes
sum to $o(q^6e)$ since $\max |D_{jk}|\ll L$.

To finish the proof, let $M_j=\sum_k D_{jk}^2$.
Given \eqref{dg:mixed} it suffices to show
\begin{equation}\label{dg:pairshift}
                     q^{-1}\sum_j g_jM_j=o(q^6 e).
\end{equation}
Indeed in \eqref{dg:negative} we can use \eqref{dg:mixed} if
the first three terms together dominate half the negative part.
Otherwise multiply the remaining bound by $2D_{jk}^2$, using
$\sum M_j=O(q^6 e)$ for the $o(1)$ term.

Put $f=|h'|$. For $\nu_z=h'_zY_{jz}$, positivity of $Y^2$
lets us split $\nu$ into its two sign parts. Bounding the
off-diagonal entries of $Y^2$ from above by $O(q^2p)$ gives
\[
 M_j=\nu^\T Y^2\nu
   \ll q^3[(Y\circ Y)(f\circ f)]_j
                         +q^2p[(|Y|f)_j]^2 .
\]
Paired with $g/q$, the first term costs $o(q^6e)$ by
\eqref{dg:shift}, since
\[
 \norm{(Y\circ Y)(f\circ f)}
 \ll q^2(\max f)\sqrt e +q^3 e/\sqrt n=o(q^2\sqrt e)
\]
by the bounds on and off constants and $e=o(q^2)$.
For fixed $\eps>0$, wherever $g_j\ge\eps q$ we have
$(|Y|f)_j=O(g_j)$ eventually, with absolute multiplier.
Indeed $|Y|\le Y+2F+2\lambda J$, $Y\one=\alpha\one$ and
$L/q=o(q)$. Thus the second term paired with $g/q$ there costs
$O(qp)\sum g_j^3=o(q^6e)$. The remaining rows contribute
at most $\eps\sum M_j$ to the left of \eqref{dg:pairshift}.
Letting $\eps$ decrease to zero proves that estimate and
completes the proof.
\end{proof}

\begin{corollary}\label{dg:tail}
For every fixed $\eps>0$,
\[
                 \E Q_i^2\one_{\{|Q_i|>\eps\}}=o_\eps(\sigma^2).
\]
\end{corollary}
\begin{proof}
Apply Lemma~\ref{dg:weighted} to the positive and negative parts
of the $i$th row of $V$, each taken nonnegative. The hypotheses
follow from \eqref{dg:small}. On distinct labels $Q_i$ differs by
$o(1)$ uniformly from the difference of the two centered sums.
Where $|Q_i|>\eps$, its square is therefore at most
$O_\eps(1)$ times the sum of their absolute cubes. Summing over
$i$ and dividing by $n^3$ proves the estimate on distinct labels.
The repeated labels were treated in Lemma~\ref{dg:second}.
\end{proof}

\section{Testing the integer count}\label{dg:integer}

The following observation isolates how integrality enters.
It also gives a bound for approximate integer counts. All the
random variables in the lemma may depend on the sequence index.

\begin{lemma}\label{dg:test}
Let $Q,U,S$ be real random variables and $\sigma>0$ a scale.
Suppose, for some fixed $c_1>0$,
\begin{gather*}
 \norm Q_2+\norm U_2=O(\sigma),\qquad
           \E QU\ge c_1\sigma^2,\\
 \E Q^2\one_{\{|Q|>\eps\}}=o_\eps(\sigma^2)
             \quad\text{for each fixed $\eps>0$},\\
 \norm S_2\ll\norm{\operatorname{dist}(S,\mathbb Z)}_2,\qquad
 |\E QS|\le o(\sigma)\norm S_2 .
\end{gather*}
Then
\[
 \liminf \frac{\norm{\operatorname{dist}(S+U,\mathbb Z)}_2}
                   {\sigma}>0.
\]
\end{lemma}
\begin{proof}
Otherwise on a subsequence choose a nearest integer $D$ to
$S+U$ with $\norm{D-S-U}_2=o(\sigma)$.
Since $\operatorname{dist}(S,\mathbb Z)\le|D-S|$, the last
line of hypotheses gives $\norm S_2=O(\sigma)$, whence
$\norm D_2=O(\sigma)$. On $|Q|\le\eps$ use
$|D|\le D^2$, and on the complement use Cauchy--Schwarz. This gives
\[
 |\E DQ|\le\eps\,\E D^2+
       \norm D_2\big(\E Q^2\one_{\{|Q|>\eps\}}\big)^{1/2}.
\]
Letting $\eps$ tend to zero after taking the limit gives
$\E DQ=o(\sigma^2)$. On the other hand
$\E DQ=\E UQ+o(\sigma^2)$ by the assumption on $S$,
a contradiction.
\end{proof}

The norm comparison for $S$ holds, for example, if
$|S|\le1-\eta$ for a fixed $\eta>0$, by a pointwise bound.

\subsection{Expansion of the common-neighbor count}

For any symmetric matrix $M$ write
\begin{gather*}
 P_M=M_{ij}+M_{jk}+M_{ki},\qquad
 N_M=\sum_z M_{iz}M_{jz}M_{kz},\\
 H_M=M_{ij}M_{ik}+M_{ji}M_{jk}+M_{ki}M_{kj}.
\end{gather*}
On distinct indices the expansion in Section~\ref{ad:sizes},
applied algebraically at $s_0$ and divided by $b_0^3$, gives
\begin{equation}\label{dg:triple}
 \begin{aligned}
 N_W&=A_0-A_1P_W+A_2H_W,\\
 A_0&=\frac{ns_0^3+3\mu s_0^2}{b_0^3},\quad
 A_1=\frac{\mu s_0}{b_0^2},\quad A_2=\frac{1-s_0}{b_0}.
 \end{aligned}
\end{equation}
The three coefficients are $O(q)$, and $A_2\asymp q$.
Write $F_T=A_0-A_1P_T+A_2H_T$. On each class of triples
with $j=0,1,2$ edges choose a nearest integer $m_j$ to the
value of $F_T$. Then
\[
 M_T=m_0+(m_1-m_0)P_T+(m_2-2m_1+m_0)H_T
\]
takes those three prescribed values, and is integral on triangles
as well. Let $I_*$ indicate distinct indices and set
\begin{equation}\label{dg:random}
 \begin{aligned}
 D&=I_*(M_T-N_T),& S&=I_*(M_T-F_T),\\
 U&=I_*(A_1P_V+Q_i+Q_j+Q_k),& Q&=I_*Q_i .
 \end{aligned}
\end{equation}
Thus $D$ is integer valued.

\begin{lemma}\label{dg:expansion}
We have $\norm U_2=O(\sigma)$ and $\norm{D-S-U}_2=o(\sigma)$.
\end{lemma}
\begin{proof}
The first assertion follows from Lemma~\ref{dg:second} and
$\E V_{ij}^2=E/n$. By \eqref{dg:triple},
\[
 D-S=I_*\big(A_1P_V-A_2(H_W-H_T)+N_W-N_T\big).
\]
Here $\norm{A_2(H_W-H_T)}_2=o(\sigma)$ even without $I_*$.
Indeed, conditioning on $i$ gives
$\E V_{ij}^2 T_{ik}^2=O(E/(nq))$, and
$\E V_{ij}^2 V_{ik}^2=o(E/n)$ by \eqref{dg:small}.

Expand $N_W-N_T$ using $T=W-V$. The term linear in the
$i$th row of $V$ is
\[
 \sum_z V_{iz}W_{jz}W_{kz}
 =Q_i+\frac{s_0}{b_0}\big((VY)_{ij}+(VY)_{ik}\big)
                 +\frac{s_0^2}{b_0^2}\sum_z V_{iz}.
\]
After $Q_i$ the terms have norms $o(\sigma)$ by
\eqref{dg:norms}, \eqref{dg:signed} and $\max E_i=o(q^2)$.
The same holds with the other two indices.

For a term with two $V$ factors and one $W$ factor the sum of
squares over all labels is
\[
 \sum_{z,w}(V^2)_{zw}^2(W^2)_{zw}
 \le O(q^3)\sum_i E_i^2+O(q^2)\tr V^4=o(q^6 nE).
\]
Here we separated the diagonal of $W^2$ and used
$\tr V^4\le\norm V_{\op}^2 nE$ with \eqref{dg:norms}.
For three $V$ factors replace $(W^2)_{zw}$ in the sum by
$(V^2)_{zw}$, of absolute value at most $\max E_i=o(q^2)$.
Since $q^6 nE\sim n^3\sigma^2$, this proves the lemma.
\end{proof}

\begin{remark}\label{dg:shared}
In the special regime of \eqref{dg:limit} one integer suffices.
Equation~\eqref{dg:nodes} gives $A_j=q-3/2+o(1)$ for $j=0,1,2$.
On a distinct triple with no edges, $D-S=A_0-N_T$. The probability
of this event tends to one by \eqref{dg:rows}. Thus
$\norm{D-S}_2=O(\sigma)=o(1)$ from Lemma~\ref{dg:expansion}
implies that some integer $\ell$ satisfies $\ell=q-3/2+o(1)$.
We may simply take $M_T=\ell(1-P_T+H_T)$, so $S=o(1)$ uniformly.
This is the choice $m_0=\ell$, $m_1=m_2=0$ in the general rule.
\end{remark}

\subsection{Orthogonality to the coefficient errors}

We first show that for any function $F$ of just two of the
indices, using its norm on all labels,
\begin{equation}\label{dg:pairtest}
                     |\E QF|\le o(\sigma)\norm F_2 .
\end{equation}
By the repeated-label bound of Lemma~\ref{dg:second} it suffices
to remove $I_*$. The conditional expectation of $Q_i$ given
$i,j$ is $(\alpha/n)(VY)_{ij}$ since $Y\one=\alpha\one$.
Its norm is $o(\sigma)$ by \eqref{dg:norms}. The same holds
given $i,k$. Given $j,k$ the expectation is
$n^{-1}(Y\diag(V\one)Y)_{jk}$. Its squared sum over $j,k$ is at most
\[
 n^{-2}\norm Y_{\op}^4\norm{V\one}^2
       =O(1)\sum_i E_i^2=o(n E q^2).
\]
After division by $n^2$ this is $o(\sigma^2)$, proving
\eqref{dg:pairtest}. In particular, by Lemma~\ref{dg:second},
\begin{equation}\label{dg:signal}
                         \E QU=(\rho^6+o(1))\sigma^2 .
\end{equation}

We also claim
\begin{equation}\label{dg:wedge}
                         \E Q H_T=o(\sigma/q).
\end{equation}
On all indices $\norm{H_T}_2=O(1/q)$ by the degree bound.
Thus we may remove $I_*$ by Lemma~\ref{dg:second}.
We may also replace $H_T$ by $H_W$ by the all-label estimate in
Lemma~\ref{dg:expansion}. Write
$K=WY=Y^2+(\alpha s_0/b_0)J$, so
$K_{iz}=O(1+q^3|G_{iz}|)$ for $z\ne i$ by \eqref{dg:ysquare}.
For the term with both factors incident to $i$ we have
\[
             \sum_{i,j,k} Q_i W_{ij} W_{ik}
                        =\sum_{i,z} V_{iz}K_{iz}^2 .
\]
For fixed $i$ the strong part costs
$O(q^4)\sqrt{|T_i|E_i}=O(q^{11/2}\sqrt{E_i})$.
On weak pairs $|G_{iz}|\ll u^2+u|V_{iz}|$, so the cost is
$O(q^2L_i+q^4 E_i)=o(q^6\sqrt{E_i})$ by
$L_i\le\sqrt{nE_i}$ and $\max E_i=o(q^2)$.
Summing gives $o(nq^6\sqrt E)$, which after division by $n^3$
is $o(\sigma/q)$.

For the term with both factors incident to $j$,
\[
       \sum_{i,j,k}Q_i W_{ij}W_{jk}
                      =\sum_{j,z}(WV)_{jz}Y_{jz}K_{jz}.
\]
Here $\fn{Y\circ K}^2=O(nq^7)$ by the $O(q^2)$ off-diagonal
bound on $K$ and the squared row norms of $Y$. On the diagonal
$K_{jj}=O(q^3)$ and $Y_{jj}=O(u)$. Apply Cauchy--Schwarz
and \eqref{dg:norms}. The term incident to $k$ has the same bound,
proving \eqref{dg:wedge}.

Finally write $S=I_*(c_0+c_1P_T+c_2H_T)$. We have
\begin{equation}\label{dg:types}
       |c_0|+q^{-1/2}|c_1|+q^{-1}|c_2|
       \ll\norm{\operatorname{dist}(S,\mathbb Z)}_2 .
\end{equation}
Indeed the probabilities of a distinct triple with zero, one
and two edges are asymptotic to $1,3\rho^3/q,3\rho^6/q^2$,
respectively.
To see the last estimate count the two incident edges first.
Only a vanishing fraction of these paths close into triangles
since the codegrees are $O(q^2)$ as shown above \eqref{dg:rows},
while $|T_i|\sim\rho^3q^3$. The other probabilities follow by
the degrees. The values of $S$ on these three events are
$c_0,c_0+c_1,c_0+2c_1+c_2$. Their absolute values are
at most $1/2$ by construction, so they equal the corresponding
distances to the integers in absolute value. This proves
\eqref{dg:types}. Since $\norm{P_T}_2=O(q^{-1/2})$ and
$\norm{H_T}_2=O(q^{-1})$, it follows also that
$\norm S_2\ll\norm{\operatorname{dist}(S,\mathbb Z)}_2$.
In particular we needed no rounding assumption on triangles.
By \eqref{dg:pairtest}, \eqref{dg:wedge} and \eqref{dg:types},
\[
                           |\E QS|\le o(\sigma)\norm S_2 .
\]

All assumptions of Lemma~\ref{dg:test} now hold by
Lemma~\ref{dg:second}, Corollary~\ref{dg:tail},
Lemma~\ref{dg:expansion} and \eqref{dg:signal}.
But the integer $D$ of \eqref{dg:random} is at root mean square
distance $o(\sigma)$ from $S+U$ by Lemma~\ref{dg:expansion}.
This contradiction proves Theorem~\ref{dg:rigid}.\hfill$\square$

\section{A test at a marked pair}\label{dg:joint}

We next show that a small enlargement of the two-node interval
alone suffices for rigidity. We also allow exceptions, measured
by their total overshoot in each row.

\begin{theorem}\label{dg:outer}
Let $n\sim q^4\to\infty$ and $\mu\asymp q$.
For $\varepsilon_q\ge0$ tending to zero put
\[
        I_q=[-a_0-\varepsilon_q q^{-2},\ s_0+\varepsilon_q q^{-3}].
\]
If a sequence of spherical three-designs satisfies
\[
        \max_i \sum_{j\ne i}\operatorname{dist}(G_{ij},I_q)=o(1),
\]
then eventually the off-diagonal products are exactly
$-a_0,s_0$.
\end{theorem}

\begin{proof}
Define $T_{ij}=\one_{\{W_{ij}\ge1/2\}}$ and $V=W-T$.
As $b_0\asymp q^{-1}$, the hypothesis gives
\[
 \delta=\varepsilon_q q^{-3}/b_0=o(q^{-2}),\quad
 \eta=\varepsilon_q q^{-2}/b_0=o(q^{-1}),\qquad
 B=(-W-\delta J)_++(W-(1+\eta)J)_+,
\]
with row sums of $B$ uniformly $o(q)$. We use $A^+,A^-$
for the two nonnegative sign parts of a matrix $A$.
Let $K=W-W\circ W$. The identities
\begin{equation}\label{dg:markkernel}
                K\one=0,\qquad KG=0,\qquad KW=\alpha K
\end{equation}
are exact by the quadrature equations and the calculation in
\eqref{dg:signed}, which for these identities does not require
any prior rounding estimates.

\smallskip\noindent\emph{Eliminating distant exceptions.}
Put $M=\max(1,\max_{i,j}|W_{ij}|)$. We have the entrywise
bounds
\[
       W^-\le\delta J+B,\qquad
       K^+\le \min(W^+,J/4),\qquad
       K^-\ll\delta J+\eta T+MB .
\]
The row sums of $W^-$ are $o(q^2)$, so those of $W^+$ are
$O(q^3)$ by \eqref{dg:matrices}. It follows that
$(K^+W^-)_{ij}=o(q)$, using $\delta\sum_tW_{it}^+$ for the
first part and $\sum_t B_{jt}/4$ for the second.
Off the diagonal we have $|G_{ij}|=O(M/q)$ and
$(W^2)_{ij}=O(q^2 M)$ by $G^2=\mu G$. Therefore
\[
 ((W^+)^2)_{ij}\le (W^2+W^+W^-+W^-W^+)_{ij}=O(q^2M)
 \qquad(i\ne j).
\]
Since $T\le2W^+$, for all distinct $i,j$ we have
\[
 (K^-W^+)_{ij}\ll\delta q^3+\eta q^2M+M^2\max_i\sum_t B_{it}
                 =o(qM^2).
\]
In particular $\alpha K_{ij}\ge-o(qM^2)$ by
\eqref{dg:markkernel}. If $M$ were unbounded then at a pair
achieving $M$ along a subsequence we would have
$K_{ij}\sim -M^2$, impossible since $\alpha\asymp q$.
We conclude that $K_{ij}\ge-o(1)$ uniformly, i.e.\
$-o(1)\le W_{ij}\le1+o(1)$.

\smallskip\noindent\emph{Transferring an error to a neighborhood.}
Since $|V|\le2|K|$ and $|K|\ll|V|$, we now have
\[
 L_i\le4\sum_t K^-_{it}=o(q^2),
\]
using $\sum_t T_{it}=O(q^3)$. Thus the degrees
$d_i=|T_i|$ are $\asymp q^3$. The codegrees are $O(q^2)$ by
$T\le2W^+$. For $i\ne j$,
\[
 \sum_{t\in T_i}K^-_{jt}
 \ll \delta d_i+\eta (T^2)_{ij}+\sum_t B_{jt}=o(q).
\]
On the same set the sum of $K^+_{jt}$ is at most
$2(K^+W^+)_{ji}$. By \eqref{dg:markkernel} and the preceding
bounds for $K^+W^-,K^-W^+$ we obtain
\begin{equation}\label{dg:marklink}
             \sum_{t\in T_i}|V_{jt}|\le O(q)|V_{ij}|+o(q)
                             \quad (i\ne j).
\end{equation}

\smallskip\noindent\emph{Testing a single pair.}
Fix $i\ne z$ arbitrarily. Choose $j,k$ independently and
uniformly from $T_z$. With probability $1-o(1)$ the indices
$i,j,k$ are distinct and pairwise nonadjacent. This follows
from the degree and codegree bounds, conditioning first on
$j$ for adjacency between $j,k$. Since
\[
 q\,\E(|V_{ij}|+|V_{ik}|+|V_{jk}|)\le 3q\max_t L_t/d_z=o(1),
\]
the identity \eqref{dg:triple} implies $N_W=A_0+o(1)$
in probability.

In $N_W-N_T$ the summand at $z$ is
$V_{iz}+o(1)$ in probability, since $T_{jz}=T_{kz}=1$
and $\E|V_{jz}|\le L_z/d_z$. For $t\ne z$ put
\[
    u_t=\E T_{jt}=(T^2)_{zt}/d_z=O(q^{-1}),\qquad
    v_t=\E |V_{jt}|\le L_t/d_z=o(q^{-1}).
\]
By \eqref{dg:marklink} we have
$\sum_{t\in T_i\setminus\{z\}}v_t
\le O(q)L_i/d_z+o(q)+L_i/d_z=o(q)$,
where the last term handles $j=i$. Independence gives
\begin{align*}
 &\E\sum_{t\ne z}|W_{it}W_{jt}W_{kt}-T_{it}T_{jt}T_{kt}|\\
 &\qquad\le\sum_{t\ne z}
     \big[|V_{it}|(u_t+v_t)^2+T_{it}(2u_tv_t+v_t^2)\big]=o(1).
\end{align*}
Hence $\operatorname{dist}(A_0-V_{iz},\mathbb Z)=o(1)$
uniformly by integrality of $N_T$. Since some off-diagonal
entry of $V$ is $o(1)$ by the row sums of $|V|$, also
$\operatorname{dist}(A_0,\mathbb Z)=o(1)$. We have
$|V|\le1/2$ eventually by the bound on $W$, so
$\max|V|=o(1)$.
Finally $m=o(q^2)$ as above and
$r\le2n\delta^2+2\max_i\sum_t B_{it}^2=o(q)$ by boundedness.
Theorem~\ref{dg:rigid} now proves the claim.
\end{proof}
\subsection{Identification of the two products}

Return to the sequence of \eqref{dg:limit}. By
Lemma~\ref{dg:scale} and \eqref{dg:nodes}, the hypotheses of
Theorem~\ref{dg:outer} hold without any exceptional products.
Thus $W=T$ eventually and the two products
are $-a_0,s_0$. Here \eqref{dg:nodes} and $n=q^4+o(q^3)$ give
\[
 A_0=q-3/2+o(1),\qquad A_1=q-3/2+o(1),\qquad A_2=q-3/2+o(1).
\]
For instance $ns_0^3+3\mu s_0^2=u^2+3u^3+o(u^3)$.

Only one triple spanning a single edge is needed. Write $p=1-s_0$.
By \eqref{dg:matrices} the graph is regular of degree
$(ns_0+p)/b_0\sim q^3$. Thus it has an edge, and the union of
the two endpoint neighborhoods has size less than $n$.
Choose a third vertex outside this union. By \eqref{dg:triple}
the number of common neighbors of these three vertices is
$A_0-A_1$. It is a nonnegative integer tending to zero.

To evaluate this difference, sum $(s_0-g)^2(a_0+g)$ over an
off-diagonal row. The sum vanishes by the two quadrature equations.
Adding the diagonal term and using the three moments gives
\[
       a_0ns_0^2+\mu(a_0-2s_0)=(1+a_0)p^2 .
\]
Consequently
\begin{equation}\label{dg:mixednode}
 A_0-A_1
   =\frac{s_0}{b_0^3}\big(ns_0^2-\mu(a_0-2s_0)\big)
   =\frac{s_0(1+a_0)}{b_0^3}\big(ns_0^2-p^2\big).
\end{equation}
Since $0<s_0<1$ eventually, vanishing forces
$s_0=1/(1+\sqrt n)$. Theorem~\ref{ad:main} identifies
the equality case and completes the proof of
Theorem~\ref{dg:main}.\hfill$\square$

\section{Separate endpoint estimates}\label{dg:ends}

We prove Theorem~\ref{dg:extreme}. We work on sequences with $q=n^{1/4}$
and $\mu\asymp q$, passing to a subsequence on which $\mu/q\to\rho>0$.
The joint estimate \eqref{dg:bothrow} follows from
Theorem~\ref{dg:outer} by contradiction, taking a sequence
of constants decreasing to zero. We now show that \emph{either}
of the following two conditions suffices for eventual exactness:
\begin{align}
 \max_i\sum_{j\ne i}(-a_0-G_{ij})_+&=o(q^{-1}), \label{dg:left}\\
 \max_i\sum_{j\ne i}(G_{ij}-s_0)_+&=o(1),\qquad
                     s(X)=O(q^{-1}). \label{dg:right}
\end{align}
Use $W,T,V$ from the proof of Theorem~\ref{dg:outer}.
The first three row power sums of $W$ coincide and are
$\sim\rho^3 q^3$.

These two criteria give \eqref{dg:both}. Indeed each row has
only $O(q^3)$ entries below $-a_0$, by the second power sum of
$W$. Thus failure of any uniform left gap yields a sequence
satisfying \eqref{dg:left}. For the right gap simply count all
$n-1$ entries and use $s_0=O(q^{-2})$.

\subsection{The smaller node}
Condition \eqref{dg:left} gives $\sum_j(W_{ij}-1)_+=o(1)$
uniformly, so $W\le1+o(1)$ entrywise.

In the zero sum $\sum_j W_{ij}^2(1-W_{ij})$ the negative
terms therefore have total magnitude $o(1)$. For $w\le1$,
$w^2(1-w)$ dominates a positive constant times
$\min(w^2,(w-1)^2)$. We obtain $E_i=o(1)$, hence
$\max|V|=o(1)$ and $L_i\le\sqrt{nE_i}=o(q^2)$.
Since $r\le\max E_i$, Theorem~\ref{dg:rigid} applies.

\subsection{The larger node}

Under \eqref{dg:right} we have $m=o(q)$ and $\tau=O(1)$
in the notation of Section~\ref{dg:quadrature}. The total
magnitude of the negative part in
\begin{equation}\label{dg:upperpower}
                  \sum_j W_{ij}(1-W_{ij})^2=0
\end{equation}
is $o(q)$ in every row. This gives $\max W=o(q^{1/3})$.
In fact $W$ is uniformly bounded. Put $B=1+\max W$, so
$|G_{jk}|\ll B/q$ off the diagonal. For fixed $i$,
\[
 \left\|\sum_j F_{ij}x_jx_j^\T\right\|_{\op}
 \le\tau+O(Bm/q)=O(1)+o(B).
\]
To see this, use the Gram matrix of $\sqrt{F_{ij}}x_j$
and bound the off-diagonal quadratic form by Cauchy--Schwarz.

The signed version of \eqref{dg:frame} now gives
\[
 \left\|\sum_j W^+_{ij}(P_i x_j)(P_i x_j)^\T\right\|_{\op}
                 \le \mu s_0/b_0+O(1)+o(B)=O(1)+o(B).
\]
Each positive term has norm $W_{ij}(1-o(1))$ since $B=o(q)$.
Hence $B=O(1)$. Since $T\le2W^+$ the tangent frame on $T_i$
also has bounded norm.

From \eqref{dg:upperpower} and $m=o(q)$ we get, uniformly,
\begin{equation}\label{dg:thin}
 E_i=o(q),\quad
       \sum_{j\notin T_i}|V_{ij}|=o(q),\quad L_i=o(q^2).
\end{equation}
Indeed $w(1-w)^2$ dominates $(w-1)^2/2$ for $w\ge1/2$
and $w/4$ for $0\le w<1/2$. Use Cauchy--Schwarz and
$|T_i|=O(q^3)$ on the strong entries to obtain the last bound.

This proves all the size hypotheses of Theorem~\ref{dg:rigid}
except that we have only $V=O(1)$ entrywise. We explain how to
run its proof with this weaker bound and \eqref{dg:thin}.
First, the estimates from \eqref{dg:rows} through
\eqref{dg:ysquare} continue to hold. The signed sums use bounded
errors and the strong tangent frame estimate has just been proved.

For a row $f$ of $V\circ V$ we now use
$\norm{f\Pi}^2\le E_i^2/\mu=o(E_i)$, since $|G_{jk}|\le1$,
to complete the proof of \eqref{dg:projection}.
The estimates on the degrees and codegrees use
$\max L_i=o(q^2)$ with bounded entries.

\smallskip\noindent\emph{Keeping the small errors.}
Choose $\gamma\downarrow0$ sufficiently slowly that
\[
          \max_i E_i=o(q\gamma^2),\qquad
          \max_i\sum_{j\notin T_i}|V_{ij}|=o(q\gamma).
\]
Set $M_{ij}=V_{ij}\one_{\{|V_{ij}|>\gamma\}}$ and $Z=V-M$.
Each row of $M$ has $o(q)$ nonzero entries. On its support the
Gram matrix is $I+o_{\op}(1)$ by the off-diagonal $O(1/q)$
bound. Consequently
\begin{equation}\label{dg:cut}
 \norm{M_{i*}\Pi}^2=O(E_i/q),\qquad
                 \left(\sum_j|M_{ij}|\right)^2=o(qE_i).
\end{equation}

We claim that for all rows, uniformly,
\begin{equation}\label{dg:keep}
                         \sum_j Z_{ij}^2\gg E_i .
\end{equation}
Suppose instead that we have rows with $E_i>0$ and left side
$o(E_i)$. Set $P=W\circ W-W$, so $\sum_j P_{ij}x_j=0$
by \eqref{dg:signed} and
$|V_{ij}|/2\le|P_{ij}|\ll|V_{ij}|$ by nearest rounding.

For $J_i=\{j:|V_{ij}|>\gamma\}$ we have, by the Gram bound
on this support,
\[
 y=\sum_{j\in J_i}P_{ij}x_j,\qquad
              \norm y^2=(1+o(1))\sum_{j\in J_i}P_{ij}^2\asymp E_i .
\]
The sum over $T_i\setminus J_i$ has squared tangent norm
$o(E_i)$ by the bounded frame. Its radial component along $x_i$
is also $o(\sqrt{E_i})$. Indeed over $T_i$ we have
$P_{ij}=V_{ij}+V_{ij}^2$ and $G_{ij}=-a_0-b_0 V_{ij}$,
so the radial sum is $O(E_i/q)$ by \eqref{dg:signed}.
Deleting $J_i$ costs $o(\sqrt{qE_i}/q)$ by \eqref{dg:cut}.
On the remaining weak entries, taking the inner product with
$y$ costs at most
\[
 \frac{O(1)}q\sum_{j\in J_i}|P_{ij}|
                   \sum_{k\notin T_i}|V_{ik}|
 \ll\frac{E_i}{q\gamma}\sum_{k\notin T_i}|V_{ik}|=o(E_i)
\]
since the supports are disjoint. Taking the inner product of
the full zero sum with $y$ gives a contradiction. This proves
\eqref{dg:keep}.

\smallskip\noindent\emph{Changing the test only.}
Keep $D,S,U$ in \eqref{dg:random}, with the full error $V$.
For $E>0$ use
\[
                   \widetilde Q=I_*\sum_z Z_{iz}Y_{jz}Y_{kz}
\]
as the test in Lemma~\ref{dg:test}. We detail the estimates
affected by this choice.

The estimates of Lemmas~\ref{dg:second} and~\ref{dg:expansion}
for the full error are unchanged. In particular the all-label
bound for the product $V_{ij}V_{ik}$ uses only
$\max E_i=o(n)$, and the terms involving $\tr V^4$ use
$\max L_i=o(q^2)$. The count of triple types in
\eqref{dg:types} is unchanged as well.

By \eqref{dg:cut}, $Z$ satisfies \eqref{dg:projection} and
\eqref{dg:norms} with the same $E$. More explicitly,
\[
 \left|\sum_j Z_{ij}\right|^2+|(ZY)_{ii}|^2
          \le O(E_i^2)+o(q E_i).
\]
Indeed the bound for $V$ follows from \eqref{dg:signed}
and $W=T+V$ and the cost of $M$ follows from bounded entries
of $Y$. Thus the repeated-label estimates of
Lemma~\ref{dg:second} hold for $Z$, and the crossed terms
with one $Z$ and one $V$ are still $o(\sigma^2)$. For the
diagonal term in the latter calculation use
$O(q^3)\sum_i(O(E_i^2)+o(qE_i))=o(q^6 nE)$.
On the same orientation the trace calculation gives
\[
 \E\big[\widetilde Q I_* Q_i\big]
       =\frac{\rho^6}{q^2 n}\sum_{i,z}Z_{iz}V_{iz}+o(\sigma^2)
       \gg\sigma^2 ,
\]
by $Z_{iz}V_{iz}=Z_{iz}^2$ and \eqref{dg:keep}.
Also $\norm{\widetilde Q}_2=O(\sigma)$.

For \eqref{dg:pairtest}, $\norm{Z\one}^2=o(q nE)$ suffices
in the conditional expectation given $j,k$. The wedge estimate
\eqref{dg:wedge} uses $|Z_{ij}|\le|V_{ij}|$ in its first sum
and $\fn{WZ}=\fn{ZW}$ in its second. Consequently
\[
 \E\widetilde Q U\gg\sigma^2,\qquad
                |\E\widetilde Q S|\le o(\sigma)\norm S_2 .
\]
Finally $r\le \tau m=o(q)$ and $\max|Z_{ij}|\le\gamma=o(1)$,
so the proof of Corollary~\ref{dg:tail} applies to the two
sign parts of each row of $Z$. The assumptions of
Lemma~\ref{dg:weighted} refer to the original design, with
the same $F$ as before. The contradiction in
Lemma~\ref{dg:test} now gives eventual exactness, completing
the proof of Theorem~\ref{dg:extreme}.\hfill$\square$

\subsection{A limitation of scalar distance distributions}

Write $P_\ell^{(d)}$ for the Gegenbauer polynomial of degree $\ell$
for the unit sphere in $\R^d$, normalized by $P_\ell^{(d)}(1)=1$.
We give row distributions satisfying all the scalar tests, with
positive excesses at both quadrature nodes as small as desired.

\begin{proposition}\label{dg:scalar}
For every even integer $Q\ge4$, put
\[
 n=(Q+1)(Q^3+1),\qquad d=Q(Q^2-Q+1).
\]
There are symmetric arrays $H\in[-1,1]^{n\times n}$ with
diagonal $1$ and six distinct off-diagonal values in each row,
with the same multiplicities in every row, such that
\[
 \sum_{j=1}^n P_\ell^{(d)}(H_{ij})=0\quad(1\le\ell\le3),
 \qquad
 \sum_{j=1}^n P_\ell^{(d)}(H_{ij})\ge\frac{11}{1024}
                         \quad(\ell\ge4)
\]
for every $i$. For each such $(n,d)$ the two excesses
$\max_{i\ne j}H_{ij}-s_0$ and $-a_0-\min_{i\ne j}H_{ij}$
can be equal, positive and arbitrarily small.
In particular these examples have $n\to\infty$ and $d\sim n^{3/4}$
along the even integers.
\end{proposition}

\begin{proof}
Start with $Q(Q^2+1)$ copies of $-1/Q$ and $Q^4$ copies of $1/Q^2$.
Their first three power sums are $-1,n/d-1,-1$, so the two
quadrature nodes are $-a_0=-1/Q$ and $s_0=1/Q^2$.
In the variable $w=(s_0-t)/b_0$, with $b_0=a_0+s_0$,
remove four copies each of $1$ and $0$ and insert two copies each of
\[
 x,\quad 1-x,\quad -u,\quad 1+u,\qquad
        x=\frac{1-c}{1+c^2},\quad u=cx,
\]
where $0<c<1$ is chosen close enough to $1$ that $0<u<x<1/128$.
Since $u(1+u)=x(1-x)$, the power sums through degree three
are unchanged. Indeed the second and third sums of $y,1-y$ are
$1-2y(1-y)$ and $1-3y(1-y)$. Returning to $t$ gives both excesses
equal to $b_0u$. The six values are distinct and have positive even
multiplicities. Including the diagonal, the moments through degree
three now agree with those of a spherical coordinate in row units,
proving the three vanishing tests.

\emph{A bound independent of the degree.}
For a fixed entry $|t|<1$ put $p_j=P_j^{(d)}(t)$ and
$D=(d-1)(d+1)$. The normalized recurrence
\cite[Tables~18.6.1 and~18.9.1]{dgNIST} gives
\[
 p_0=1,\qquad p_1=t,\qquad
 p_{j+1}-tp_j=\frac{j}{j+d-2}(tp_j-p_{j-1})\quad(j\ge1).
\]
Thus $E_j=(1-t^2)p_j^2+(p_{j+1}-tp_j)^2$ is nonincreasing,
since $E_{j-1}=(1-t^2)p_j^2+(tp_j-p_{j-1})^2$.
With
\[
 B=t^4+\frac{2t^2(1-t^2)}{d-1}+\frac{3(1-t^2)^2}{D},
\]
substitution of $p_4,p_5$ gives the identity
\[
 D^2\big((1-t^2)B^2-E_4\big)
 =16t^2(d-2)(1-t^2)^2
       \big(((d+2)t^2-1)^2+2(1-t^2)^2\big).
\]
Consequently $|p_j|\le B$ for $j\ge4$. The same $B$ is the
fourth absolute moment of the base in the Laplace integral
\cite[Eq.~18.10.4]{dgNIST}.

\emph{The sum in a row.}
Every off-diagonal entry has $|t|\le65/(64Q)$ and hence
$t^2\le17/(16Q^2)$. Summing with multiplicity in a fixed row and using its second moment, we obtain
\[
 \sum_{t\ \mathrm{off\ diagonal}}\abs{P_\ell^{(d)}(t)}
 \le\left(\frac{17}{16Q^2}+\frac{2}{d-1}\right)
             \left(\frac nd-1\right)+\frac{3(n-1)}{D}
 \le\frac{1013}{1024}\qquad(\ell\ge4).
\]
Indeed $n/d-1\le21Q/16$, $n-1\le81Q^4/64$ and
$d-1\ge3Q^3/4$. These give $357/(256Q)+41/(4Q^2)$,
maximal at $Q=4$. The diagonal contributes one.

Finally $n$ is odd. Assign each value of multiplicity $m$
to $m/2$ pairs of nonzero offsets $\{\pm z\}$ in
$\mathbb Z/n\mathbb Z$, using each pair once. For $i\ne j$
give $H_{ij}$ the value assigned to $j-i$.
This realizes the list symmetrically.
\end{proof}

The arrays here are formal. No Gram realization is asserted.
In particular the vanishing tests do not impose the mixed moment
identities used in the common-neighbor argument.

\section*{Verification and disclosure}
The proof is independent of computer algebra. The accompanying
standard-library Python scripts reproduce the finite rational
bounds and check polynomial identities and example graphs.
Starting from the three moment equations and a missing antipode,
the Lean~4.36 supplement proves the separation bound, classifies
the Gram matrices, constructs the designs from the indicated
graphs and proves Lemmas~\ref{ad:mid} and~\ref{dg:scale}.
It also proves \eqref{dg:nodes}, the identification in
Section~\ref{dg:joint} and Proposition~\ref{dg:scalar}.
For Theorem~\ref{dg:main} it gives a second proof using the
Gram matrix and one integer count, described in \texttt{FINITE.md}.
The two endpoint bounds of Theorem~\ref{dg:extreme} and the
more general rigidity argument are proved in the text and are
outside the scope of the Lean supplement. See \texttt{CLAIMS.md} for the precise scope.
OpenAI Codex generated the mathematical arguments, Lean proofs,
computations and manuscript under the author's direction.
The checks are internal. The paper has not undergone external peer review.
The author is responsible for the mathematical claims.

\end{document}